\documentclass[10pt,reqno]{amsart}
\ifdefined\pdfinfoomitdate\pdfinfoomitdate=1\fi
\ifdefined\pdfsuppressptexinfo\pdfsuppressptexinfo=15\fi
\ifdefined\pdftrailerid\pdftrailerid{}\fi
\usepackage[a5paper,inner=16mm,outer=16mm,top=17mm,bottom=18mm,
            headheight=12pt,headsep=6mm]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,mathtools}
\usepackage[expansion=false]{microtype}
\usepackage[dvipsnames]{xcolor}
\usepackage[colorlinks,linkcolor=MidnightBlue,citecolor=MidnightBlue,
            urlcolor=MidnightBlue]{hyperref}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\newcommand{\C}{\mathbb C}
\newcommand{\Z}{\mathbb Z}
\newcommand{\arx}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\pp}{\mathfrak p}
\newcommand{\D}{\Delta}
\newcommand{\F}{\mathcal F}
\newcommand{\pairs}{\mathcal P}
\DeclareMathOperator{\rad}{rad}
\DeclareMathOperator{\Hom}{Hom}
\numberwithin{equation}{section}
\title[Saturation in type D]{An exact saturation criterion for the type D realization of cyclotomic Brauer algebras}
\date{27 December 2026 \quad AI-generated research draft}
\subjclass[2020]{17B10, 16G10, 20C08}
\keywords{Cyclotomic Brauer algebra, parabolic Verma module, Jantzen coefficient, tensor product}
\begin{document}
\begin{abstract}
We determine when the parabolic Verma supports in the type D
construction of Rui and Song are saturated. For a simple inducing
module and disjoint auxiliary parameters, the criterion consists
of one inequality for each ordered pair of blocks whose parameters
differ by an integer and whose lower endpoints decrease. We also
determine every tensor degree of failure. An infinite family
violates saturation in degree one despite satisfying the auxiliary
choices in Rui and Song's construction. Conversely, every ordered
tuple of complex parameters admits arbitrarily large block lengths
with simultaneous saturation through any prescribed degree.
This gives the realization needed for the decomposition formula
of Rui and Song under their moment hypothesis.
\end{abstract}
\maketitle

\section{Introduction}
Rui and Song \cite[Condition 1.2 and Conjecture 1]{RS} ask whether
the labels in certain tensor products form a downward closed set
for the order generated by composition factors of parabolic Verma
modules. Their application concerns the cyclotomic Nazarov--Wenzl
algebra, called the cyclotomic Brauer algebra in \cite{GR,RS}.
For a parameter tuple of length $k$ they embed the problem into
a level $2k$ endomorphism algebra. The $k$ extra parameters depend
on auxiliary block lengths. These lengths affect saturation even
for a fixed tuple and arbitrarily large ambient rank.

Fix positive integers $k,r$ and an ordered tuple
$\mathbf u=(u_1,\ldots,u_k)\in\C^k$. Choose integers $q_s\ge 2r$
with $n=\sum_s q_s\ge4$. Put
\[
   p_s=\sum_{a=1}^s q_a,\qquad p_0=0,\qquad v_s=q_s-u_s.
\]
We say that $a,b\in\C$ are $r$-disjoint if each of $a+b,a-b$
that is an integer has absolute value at least $r$. We assume
throughout that
\begin{equation}\label{disjoint}
\begin{aligned}
  &v_s\text{ is }r\text{-disjoint from every }u_t,\\
  &v_s\text{ is }r\text{-disjoint from }v_t\text{ for }s\ne t.
\end{aligned}
\end{equation}
This is the successive disjointness of the appended parameters
$v_k,\ldots,v_1$ in \cite[Theorem A and (1.7)]{RS}.

Use $\mathfrak g=\mathfrak{so}_{2n}(\C)$ with positive roots
$\varepsilon_i\pm\varepsilon_j$ for $i<j$. Take the standard
parabolic $\pp$ with Levi roots the differences of coordinates
in the same block $(p_{s-1},p_s]$. The scalar weight $\lambda_c$
has constant value
\[
     c_s=u_s+p_{s-1}-n+\tfrac12
\]
in block $s$. Let $\D(\xi)$ be the parabolic Verma module of
highest weight $\xi$ and $L(\xi)$ its simple head. For the natural
module $V$, denote the support of a parabolic Verma flag by
\[
  \F_j=\{\xi:(\D(\lambda_c)\otimes V^{\otimes j}:\D(\xi))>0\}.
\]
A set $S$ is \emph{saturated} if $\xi\in S$ and
$[\D(\xi):L(\eta)]>0$ imply $\eta\in S$. Equivalently $S$ is
closed under all finite chains of such steps in the entire
parabolic category $\mathcal O^{\pp}$. This gives precisely
the order used in \cite[Condition 1.2]{RS}.

Consider the set of ordered pairs
\begin{equation}\label{pairs}
 \pairs=\{(s,t):s<t,\quad u_t-u_s\in\Z,\quad v_t-v_s\ge r\}.
\end{equation}
The last comparison is between integers once $u_t-u_s\in\Z$.
Write $d_{st}=u_t-u_s$ and put $d=\min_{(s,t)\in\pairs}d_{st}$,
where the minimum of the empty set is $+\infty$.

\begin{theorem}\label{main}
Suppose that $\D(\lambda_c)$ is simple. Then $d\ge0$. For each
$0\le j\le r$, the set $\F_j$ is saturated if and only if $d\ge j$.
In particular, Condition~1.2 of \cite{RS}
holds exactly when
\[
                  u_t-u_s\ge r\qquad ((s,t)\in\pairs).
\]
If $d<r$, saturation fails in every degree from $d+1$ through $r$.
\end{theorem}

Theorem~\ref{main} takes simplicity as a hypothesis to match
\cite[Assumption 1.1]{RS}. Section~\ref{classify} gives a numerical
test for simplicity as well. Section~\ref{applications} distinguishes
the two quantifiers in the question. The universal assertion fails
for $\mathbf u=(-3,-2,-2)$ with lengths allowed by the authors'
construction. For every $\mathbf u$ we give an explicit rule for
choosing other lengths that achieve saturation. The even-degree
moment hypothesis enters only in the application to decomposition
numbers and in checking that the example lies within the scope of
the conjecture.

\section{Preliminaries and the reflection test}
Let $I$ be the Levi simple roots, $W_I$ the Levi Weyl group,
$\Phi_I$ the Levi root system and $\rho$ the half-sum of the
positive roots. Parabolic labels are weights dominant integral
on the Levi simple coroots. Their other coordinates need not
be integral. We first recall a standard consequence of the
radical sum formula.

For $\xi$ a parabolic label put $X=\xi+\rho$. For each
$\beta\in\Phi^+\setminus\Phi_I$ with
$m=\langle X,\beta^\vee\rangle\in\Z_{>0}$, form $s_\beta X$.
Discard it if it is Levi-singular. Otherwise let $w\in W_I$
be the unique element for which $ws_\beta X$ is strictly
Levi-dominant. The label $\eta=ws_\beta X-\rho$ then receives
the contribution $(-1)^{\ell(w)}$. Write $c(\xi,\eta)$ for the
sum of the contributions to $\eta$. The integrality required
for sorting follows since $s_\beta X=X-m\beta$.

In the Grothendieck group the radical sum formula gives
\begin{equation}\label{sum}
   \sum_{i>0}[\rad^i\D(\xi)]
           =\sum_\eta c(\xi,\eta)[\D(\eta)].
\end{equation}
This is \cite[Proposition 4.5 and Theorem 4.8]{Hu} with shifted
parameter $X$, also stated in \cite[Proposition 6.9]{GR}.
The left side contains each non-head composition factor with
positive coefficient in the simple basis. Each standard has finite
length, with its head occurring once and all other factors strictly
lower in the usual highest-weight order.

\begin{proposition}\label{test}
A finite set $S$ of parabolic labels is saturated if and only if
$c(\xi,\eta)=0$ whenever $\xi\in S$ and $\eta\notin S$.
\end{proposition}
\begin{proof}
If $S$ is saturated, the standards on $S$ and the simples on $S$
have the same integral span by unitriangularity. For $\xi\in S$
the left side of \eqref{sum} lies in that span. The standard
classes are linearly independent by highest-weight triangularity,
so the stated vanishing follows.

Conversely, suppose the vanishing holds. Every label with nonzero
coefficient on the right of \eqref{sum} is strictly lower than
$\xi$. Indeed, any maximal one among the finitely many such labels
contributes its head with nonzero coefficient, hence lies strictly
below $\xi$ by the left side. Every other label is below a maximal
one. Were there an outside simple factor of a standard in $S$,
choose a minimal offending $\xi$ in $S$. The factor would occur
on the left of \eqref{sum}, whereas every term on the right would
be a lower standard on $S$ having no outside factor. This is
impossible.
\end{proof}

In our parabolic, the shifted coordinates of each label are strictly
decreasing in each block, where entries in a common coset of $\Z$
are ordered by real part. Levi singularity is a repeated entry within
one block. Call a reflection \emph{retained} if it passes the
positive integral pairing and Levi regularity tests above.

\begin{lemma}\label{unique}
For fixed $X$ in this type D parabolic, distinct retained reflections
give distinct sorted labels. Consequently a finite set is saturated
exactly when it contains the output of each retained reflection at
each of its labels.
\end{lemma}
\begin{proof}
A difference root exchanges two distinct entries in different
blocks and preserves the sum of all coordinates. A sum root
replaces $x,y$ by $-y,-x$ and decreases the sum by $2m>0$.
The two types therefore have disjoint outputs. For entries in
different blocks, each affected block loses precisely one value
and gains a different one. Regularity and distinctness of the old
entries let us recover both removed positions from the old and new
block sets. The remaining possibility is a sum root within one block.
If $x,y\ne0$, then $\{x,y\}$ and $\{-x,-y\}$ are disjoint since
$x+y>0$. Both deleted values determine their positions. If one value
is zero, only the nonzero value is deleted, and the other position
is the unique zero. Thus each retained output has coefficient
$1$ or $-1$ in \eqref{sum}. Apply Proposition~\ref{test}.
\end{proof}

\begin{lemma}\label{support}
The set $\F_j$ consists of $\lambda_c+\delta$ with weakly decreasing
integer displacements $\delta$ in each block and
\[
               \|\delta\|_1\le j,\qquad
               \|\delta\|_1\equiv j\pmod 2,
               \qquad \|\delta\|_1=\sum_i|\delta_i|.
\]
\end{lemma}
\begin{proof}
We give the argument for \cite[(3.23)]{RS}. The restriction of $V$
to the Levi is the sum of the natural module and its dual for each
general linear factor. These give a parabolic filtration of $V$
with trivial nilradical action on the sections. Indeed, filter by
decreasing eigenvalue of a grading element central in the Levi and
strictly positive on the nilradical roots, then split each Levi
section. The tensor identity and exactness of parabolic induction
now reduce a tensor step to the general linear Pieri rule. After
removing the scalar Lie algebra character in each block, that rule
allows precisely a change by $1$ or $-1$ in one coordinate preserving
weak decrease.

The norm and parity constraints follow. Conversely, form all positive
entries from the top down and the negative entries from the bottom
up, in unit steps. These $\|\delta\|_1$ steps preserve weak decrease.
Insert any remaining steps at the start in pairs, adding one to the
first entry of a block and undoing the addition.
\end{proof}

\section{The numerical criterion}\label{classify}
Since $\rho_i=n-i$, the shifted scalar weight in block $s$ is
the list
\begin{equation}\label{base}
 B_{s,i}=U_s+1-i\quad (1\le i\le q_s),\qquad
 U_s=u_s-\tfrac12,\qquad L_s=\tfrac12-v_s.
\end{equation}
Here $U_s$ is its first entry and $L_s$ its last.
For $\xi=\lambda_c+\delta\in\F_j$, write $X_s$ for block $s$ of
$X=\xi+\rho$. Let $P_s$ be the sum of the positive displacements
in that block and $N_s$ the sum of the absolute values of its
negative displacements. Thus
\[
    \sum_s(P_s+N_s)=\|\delta\|_1\le j\le r.
\]
For $a-b\in\Z$ let $[a,b]_{\Z}=\{a+i:i\in\Z,\ 0\le i\le b-a\}$.

\begin{lemma}\label{interval}
The entries in block $s$ satisfy
\begin{equation}\label{contain}
 [L_s+N_s,U_s-P_s]_{\Z}
    \ \subseteq\ X_s\ \subseteq\ [L_s-N_s,U_s+P_s]_{\Z}.
\end{equation}
Suppose one or several entries are decreased by positive integers
to values at least $L_s+N_s$, with the resulting entries distinct.
After sorting, the block's contribution to $\|\delta\|_1$ decreases
by exactly the total decrement. Increasing a single entry by $m>0$
and sorting increases this contribution by at most $m$.
\end{lemma}
\begin{proof}
Weak decrease confines positive displacements to the first $P_s$
positions and negative ones to the last $N_s$. The two ranges
leave a nonempty middle interval since $P_s+N_s\le r<q_s$.
This proves \eqref{contain}.

The position $q_s-N_s$ has value $L_s+N_s$ and is unaffected
by the decreases. Distinctness forces the new values to be strictly
above it. Thus this position and all following ones are unchanged
after sorting. Every earlier entry is at least its corresponding
$B_{s,i}$ by strict decrease in unit lattice steps from that
position. The affected displacements remain nonnegative, proving
the exact change. For an increase, each sorted coordinate weakly
increases and the increments sum to $m$. Apply the triangle
inequality.
\end{proof}

For any retained reflection, write $B+\delta'$ for the sorted
output before subtracting $\rho$. The displacements $\delta'$ are
integers decreasing weakly in each block. Their sum equals the old
sum for a difference root and drops by $2m$ for a sum root. Thus
$\|\delta'\|_1\equiv\|\delta\|_1\pmod2$. In particular it suffices
for membership in $\F_j$ to show that the norm does not increase.

\subsection{Sum roots}
For $u_s+u_t\in\Z$ define
\[
 A_{st}=v_s-u_t=q_s-u_s-u_t=-U_t-L_s.
\]
By \eqref{disjoint}, $|A_{st}|\ge r$. Consider two requirements.
\begin{enumerate}
\item[(S1)] For $s<t$ with $u_s+u_t\in\Z$ one has
$\max(A_{st},A_{ts})\ge r$.
\item[(S2)] For every $s$ with $2u_s\in\Z$ one has
$A_{ss}\ge r$, or else $r=1$, $q_s$ is odd and $A_{ss}=-1$.
\end{enumerate}

\begin{lemma}\label{sums}
Let $0\le j\le r$. If either requirement fails, some retained sum
reflection at a label of $\F_j$ has output outside $\F_j$.
If both hold, every retained sum reflection at a label in $\F_j$
decreases the norm by $2m$.
\end{lemma}
\begin{proof}
The pairing of a sum root joining $x\in X_s$ to $y\in X_t$ is
$m=x+y$, integral only if $u_s+u_t\in\Z$.

For the cases of failure, start at the label obtained by increasing
the first scalar entry of block $s$ by $j$. This is in $\F_j$.
It suffices to exhibit a retained sum reflection with $m>j$,
since the sum of the output displacements is $j-2m<-j$.

First take $s\ne t$. If $A_{st},A_{ts}\le-r$, use the indicated
label and choose $x=U_s+j$, $y=U_t$. Then $-y<L_s$ and
$-x<L_t$, so both replacements give new minima. Also
$m=j+U_s+U_t>j$ since $-U_t<L_s\le U_s$.

If $A_{st}\ge r$ and $A_{ts}\le-r$, then
$L_t\ge-U_s+r$ and $U_t\le-L_s-r$. Consequently
\[
  L_t-N_t\ge-U_s+P_s,\qquad U_t+P_t\le-L_s-N_s.
\]
The cosets agree because $u_s+u_t$ is integral.
By \eqref{contain}, $X_t\subseteq -X_s$. If $m>0$, the new
value $-y$ duplicates an entry different from $x$ in block $s$.
The reflection is discarded. Exchanging $s$ and $t$ covers the
other mixed case.

If $A_{st},A_{ts}\ge r$ then
\[
   -y\ge-U_t-P_t=L_s+A_{st}-P_t\ge L_s+N_s,
\]
and likewise $-x\ge L_t+N_t$. The decrease of each of $x,y$ is
$m$. Lemma~\ref{interval} applies in the two blocks. The same
argument works for $s=t$ and $A_{ss}\ge r$, since
$P_s+N_s\le r$ and the lemma permits simultaneous decreases.
It also covers a zero entry.

It remains to take $s=t$ with $a=-A_{ss}\ge r$.
Write $q=q_s$, $U=U_s$, $L=L_s$, so $2U=q+a-1$ and $L=-U+a$.
For $a\ge2$, take the indicated label and use $U+j,U-1$. Their sum
is $j+q+a-2>j$ and both negatives lie below $L$. For $a=1$ and
$q$ even, the entries $U+j=q/2+j$ and $0$ give a retained
reflection with $m>j$ because $-U-j<L$ and zero stays in the set.
This proves the remaining assertions about failure of the requirements.

Finally, for $a=1$ and $q$ odd, $r=1$ and all entries are
half-integers outside $\Z$. The scalar list contains opposite
pairs except for $U=q/2$. Adding one to the first entry merely
changes this unpaired value to $U+1$. Subtracting one from the
last replaces $1-U$ by $-U$, leaving just $U-1$ unpaired.
These and the unchanged list exhaust the possibilities.
A retained reflection with positive pairing would need two
unpaired entries since neither entry is zero and they cannot
be opposite. This proves the lemma.
\end{proof}

\subsection{Difference roots}
\begin{lemma}\label{diff}
Let $0\le j\le r$. If $j\le d$, every retained difference
reflection at a label in $\F_j$ weakly decreases the norm. If
$j>d$, some retained difference reflection at a label in
$\F_j$ has output outside $\F_j$.
\end{lemma}
\begin{proof}
A positive non-Levi difference root exchanges $x\in X_s$ and
$y\in X_t$ with $s<t$. We need $x-y=m\in\Z_{>0}$, hence
$u_t-u_s\in\Z$. By \eqref{disjoint} the integer
$L_s-L_t=v_t-v_s$ has absolute value at least $r$.

If $L_t-L_s\ge r$, then
$y\ge L_t-N_t\ge L_s+N_s$. Lemma~\ref{interval} shows that the
first block loses exactly $m$ in norm and the second gains at
most $m$.

The remaining pairs belong to $\pairs$. If $j\le d_{st}$, then
\[
  L_s-N_s\ge L_t+N_t,\qquad
  U_s+P_s\le U_t-P_t.
\]
By \eqref{contain} we have $X_s\subseteq X_t$. Exchanging
$x>y$ would repeat $x$ in the later block. This proves the
assertion when $j\le d$.

Now suppose $j>d$ and choose a pair realizing $d$.
Add $j$ to the first displacement of block $s$ and leave all other
displacements zero. This gives a label of $\F_j$. Exchange
\[
            x=U_s+j=U_t+(j-d),\qquad y=L_t.
\]
Here $m=q_t-1+j-d>j$, since $d<j\le r<q_t$.
The new values give a new minimum in block $s$ and a new maximum
in block $t$, so the reflection is retained.
After sorting, the displacements in these two blocks are
\[
  (\underbrace{-1,\ldots,-1}_{q_s-1},-(L_s-L_t)),
       \qquad (j-d,\underbrace{1,\ldots,1}_{q_t-1}).
\]
The norm equals
\[
        q_s-1+(L_s-L_t)+j-d+q_t-1=2m-j>j
\]
because $L_s-L_t=q_t-q_s-d$ and $q_t\ge2r$.
This is the required outside label.
\end{proof}

\begin{proposition}\label{simple}
Under \eqref{disjoint}, for each $0\le j\le r$, $\F_j$ is saturated
exactly when \textup{(S1)}, \textup{(S2)} and $d\ge j$ hold.
In particular $\D(\lambda_c)$ is simple exactly when \textup{(S1)},
\textup{(S2)} and $d\ge0$ hold.
\end{proposition}
\begin{proof}
When the three criteria hold, Lemmas~\ref{sums} and \ref{diff}
show that the norm cannot increase. Parity is preserved, so all
retained outputs stay in $\F_j$ by Lemma~\ref{support}. If any
criterion fails the same two reflection lemmas give a retained
output outside $\F_j$. Apply Lemma~\ref{unique} in both directions.
The last claim follows at $j=0$ because the singleton
$\F_0=\{\lambda_c\}$ is saturated exactly when its standard is
simple, the head occurring once.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{main}]
By Proposition~\ref{simple}, simplicity gives both sum conditions
and $d\ge0$. Its first assertion then leaves exactly $d\ge j$
as the test for $\F_j$. Taking $j=r$ tests all degrees at once.
\end{proof}

\section{Applications to the conjecture}\label{applications}
\subsection{Failure for admissible lengths}
In the notation of \cite[(1.14)]{RS}, the condition
$\Phi_A\cap\Psi^+_{\lambda_c}\ne\varnothing$ says that at least
one positive difference root outside the Levi has positive integral
pairing with $\lambda_c+\rho$. This concerns the pairing before
discarding Levi-singular reflections.

\begin{corollary}\label{bad}
Let $r\ge1$ and $\mathbf u=(-3,-2,-2)$. Choose
\[
 q_1\ge2r+5,\qquad q_2\ge q_1+r+1,\qquad q_3\ge q_2+r.
\]
These choices satisfy the simplicity and disjointness requirements of
\cite[Theorem B and Lemma 4.1]{RS} and the even-degree moment
proviso. Then $\Phi_A\cap\Psi^+_{\lambda_c}\ne\varnothing$,
but $\F_j$ fails saturation for every $1\le j\le r$.
\end{corollary}
\begin{proof}
The appended parameters in order are $q_3+2,q_2+2,q_1+3$.
Their consecutive differences are at least $r$, and their pairwise
sums and sums or differences with the original parameters are
greater than $r$. The chosen order has
$u_1-u_2=u_1-u_3=-1$, $u_2-u_3=0$, and the lengths satisfy even
the construction inequalities \cite[(3.14), (3.19)]{RS}.
All $A_{st}$ are at least $r$ and the minimum $d=0$ is attained
at $(2,3)$. Proposition~\ref{simple} gives simplicity. The simple
standard is tilting by contragredient duality. The difference root
joining the first position in block two to the last in block three
has pairing $q_3-1>0$ at the scalar weight.

For completeness, the moment generating function for actual
level-$k$ parameters $\mathbf z$ in \cite[(2.2)]{RS} is
\[
 \sum_{i\ge0}\omega_i t^{-i}+t-\tfrac12
   =\bigl(t-\tfrac12(-1)^k\bigr)
        \prod_{a=1}^k\frac{t+z_a}{t-z_a}.
\]
At level three this gives $\omega_0=1+2\sum_a z_a$.
Thus $\omega_0=15$ for $\mathbf z=-\mathbf u$, the parameters
of the small algebra in \cite[Theorem D]{RS}. For $\mathbf z=\mathbf u$
the value is $-13$, also nonzero.

Finally Theorem~\ref{main} gives failure at every positive degree
through $r$. In degree one,
increase the first entry of the second block by one. The reflection
in the root just described exchanges $-3/2$ and $-q_3-3/2$.
The sorted output has norm $2q_3-1$ and coefficient
$(-1)^{q_2+q_3-2}$ by the two sorting permutations and
Lemma~\ref{unique}.
\end{proof}

For $r=1$ and $(q_1,q_2,q_3)=(8,10,11)$ this coefficient is $-1$.
It detects failure of closure of the whole set. It cannot be read
as a multiplicity of the outside simple in the particular standard.
The example disproves the assertion of \cite[Conjecture 1]{RS}
if quantified over all permissible choices. It does not contradict
the conditional theorem there.

\subsection{Existence for every tuple}
\begin{corollary}\label{good}
For every ordered tuple $\mathbf u\in\C^k$ and every $r\ge1$
there are arbitrarily large lengths satisfying \eqref{disjoint}
for which $\D(\lambda_c)$ is simple and tilting, and
$\F_0,\ldots,\F_r$ are saturated.
\end{corollary}
\begin{proof}
Let $M=\max_t|\operatorname{Re}u_t|$. Choose $q_k$ and then
$q_{k-1},\ldots,q_1$ in turn so that
\begin{equation}\label{choose}
\begin{aligned}
 q_s&\ge2r+2,\qquad \operatorname{Re}v_s>M+2r+1,\\
 \operatorname{Re}(v_s-v_{s+1})&>2r\qquad (1\le s<k).
\end{aligned}
\end{equation}
Each step imposes only lower bounds on one integer. These inequalities
give \eqref{disjoint} and both sum conditions. Moreover,
$\pairs=\varnothing$ since $\operatorname{Re}v_s$ strictly decreases
with $s$. Apply Proposition~\ref{simple} and Theorem~\ref{main}.
Simplicity again implies the tilting assertion by duality.
\end{proof}

\subsection{The decomposition formula}
We record explicitly which conclusion about decomposition numbers
follows. Use $B_{k,r}((-1)^k\mathbf u)$ with its admissible moments,
and set $\mathbf z=(u_1,\ldots,u_k,v_k,\ldots,v_1)$.
Write $T^{\pp}(\zeta)$ for the indecomposable tilting module of
highest weight $\zeta$ and $M_r=\D(\lambda_c)\otimes V^{\otimes r}$.
Use the right cell modules $S(\xi)=\Hom_{\mathcal O^{\pp}}
(\D(\xi),M_r)$ of $B_{2k,r}(\mathbf z)$ and their cellular form
quotients $D(\xi)$ as in \cite[(1.8)--(1.11)]{RS}. Let $e$ be
the idempotent of \cite[Theorems A and C]{RS}.

\begin{corollary}
Suppose $r$ is odd, or $r$ is even and $\omega_i\ne0$ for some
$0\le i<k$ at level $k$. For any ordered tuple, lengths chosen
by \eqref{choose} give the formula
\[
     [S(\xi)e:D(\zeta)e]=(T^{\pp}(\zeta):\D(\xi))
\]
for the cell modules and simple modules of the corner construction,
with $S(\xi)e\ne0$ and $D(\zeta)e\ne0$.
\end{corollary}
\begin{proof}
The construction gives the parameters of \cite[(1.6)--(1.7)]{RS}.
Corollary~\ref{good} establishes simplicity, disjointness and
Condition~1.2. The length bounds imply \cite[Assumption 1.1]{GR}.
In particular the choices in the proof of \cite[Theorem B]{RS}
are unnecessary here, since we have proved simplicity directly.
The hypotheses of \cite[Theorems C and D]{RS} now hold. The first
identifies the corner with the small algebra, and the second identifies
its surviving cell and simple labels and yields the displayed
multiplicity in part (4).
\end{proof}

The conclusion uses the cellular structure transported through
this corner. Comparison with other choices of cellular basis is
a separate question. The saturation criterion itself has no
hypothesis on the moments.

\end{document}